\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=28mm,bottom=29mm,
            headheight=14pt,headsep=15pt]{geometry}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Modular symbols at fixed denominators, I. The variance shift},
 pdfauthor={Weijia Wang},
 pdfsubject={Variance of weight two modular symbols at individual denominators},
 pdfkeywords={modular symbols, variance shift, additive twists, Kloosterman sums}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\E}{\mathbb E}
\newcommand{\U}{\mathcal U}
\newcommand{\Ac}{\mathcal A}
\newcommand{\Ec}{\mathcal E}
\newcommand{\Dc}{\mathcal D}
\newcommand{\Ca}{\mathcal C}
\newcommand{\Jc}{\mathcal J}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\geu}{\gamma_{\rm E}}
\newcommand{\half}{\tfrac12}
\newcommand{\dd}{\mathop{}\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ind}{\mathbf 1}
\newcommand{\intline}[1]{\frac{1}{2\pi i}\int_{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\FP}{FP}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\allowdisplaybreaks[1]
\title[Modular symbols at fixed denominators, I]{Modular symbols at fixed denominators, I\\The variance shift}
\author{Weijia Wang}
\address{School of Mathematics, Shandong University, Jinan, Shandong 250100, P. R. China}
\date{29 December 2026}

\begin{document}
\begin{abstract}
Let $f$ be a fixed normalised newform of weight two, level $N$ and trivial
character. As $a$ runs through the reduced residue classes modulo
$c$, the real and imaginary parts of the modular symbol at $a/c$
each have variance $R\log c+D_{(c,N)}+O_{f,\eps}(c^{-1/72+\eps})$
as $c\to\infty$. This proves the variance shift conjecture of
Mazur and Rubin. The shift depends on the finite part of a
Rankin--Selberg series averaged over the cusps of denominator $(c,N)$.
An asymmetric approximate functional equation leaves only the
original newform in the shifted convolution sums. We determine how
the shifts change under Atkin--Lehner involutions and under quadratic
twisting from level $3M$ to $9M$ for $3\nmid M$, and compute the
six shifts at level $45$.
\end{abstract}
\maketitle
\markboth{Modular symbols at fixed denominators, I}{The variance shift}

\section{Introduction}

Let $f\in S_2(\Gamma_0(N))$ be a normalised newform of trivial
character, with Fourier expansion
\begin{equation*}
 f(z)=\sum_{n\ge1}a_f(n)\e(nz),\qquad
 \lambda_f(n)=a_f(n)n^{-1/2},\qquad \e(t)=\exp(2\pi it).
\end{equation*}
For an integer $c\ge2$, equip $\U_c=(\Z/c\Z)^\times$ with the uniform
probability measure and write $\E_c$ and $\Var_c$ for expectation and
variance on $\U_c$. Define
\begin{equation*}
 Z_c(a)=2\pi i\int_{i\infty}^{a/c} f(z)\dd z,\qquad
 X_c=\re Z_c,\qquad Y_c=\im Z_c,
\end{equation*}
where the integral is taken vertically and depends only on $a\pmod c$
by periodicity.

Mazur and Rubin conjectured that, for a modular symbol attached to an
elliptic curve, the variance minus its logarithmic main term converges
as $c\to\infty$ with $(c,N)$ fixed \cite[pp.~4, 24]{MR}. In particular,
the limits along $p^2$ and $pr$ should agree as the distinct primes
$p$ and $r$ tend to infinity with $(pr,N)=1$.

For squarefree $N$, Petridis and Risager \cite[Theorem~1.6]{PR}
computed this limit on averaging over $c$ with weight $\ph(c)$.
Blomer, Fouvry, Kowalski, Michel, Mili\'cevi\'c and Sawin
\cite[Theorem~1.15]{BFK} obtained a power saving for the complex
second moment at prime denominators. For arbitrary $c$, Kim and Lee
\cite[Theorem~B and Remark~7.5]{KL} proved a central limit theorem
and determined the variance up to $o(\log c)$. To identify the
constant term for each real coordinate, we need an asymptotic
formula for $\E_c|Z_c|^2$ with error $o(1)$ and a bound of the
same order for $\E_c Z_c^2$.

\subsection{The variance formula}
Write $\Gamma=\Gamma_0(N)$ and $\dd\mu=\dd x\dd y/y^2$ on $\HH$. Put
\begin{equation*}
 F(z)=y^2|f(z)|^2,\qquad
 R=\frac{16\pi^2}{\vol(\Gamma\backslash\HH)}\int_{\Gamma\backslash\HH}F(z)\dd\mu(z).
\end{equation*}
The integral here is the square of the unnormalised Petersson norm of $f$.

\pagebreak[3]
For $d\mid N$, write $\Ca_d$ for the $\Gamma$-cusps represented
by reduced $a/c$ with $(c,N)=d$, including $\infty$ for $d=N$.
These cusps have width $w_d=N/(N,d^2)$. For $\fa\in\Ca_d$, choose
$\gamma_\fa\in\SL_2(\Z)$ taking $\infty$ to a representative of $\fa$ and set
\begin{equation*}
 \sigma_{\fa}=\gamma_{\fa}\diag(\sqrt{w_d},1/\sqrt{w_d}),
 \qquad f_{\fa}=f|_2\sigma_{\fa}.
\end{equation*}
Then $f_\fa$ has period one. For any period-one cusp form $H$ of
weight two define $a_H(n)$ and $\lambda_H(n)$ as for $f$ and put
\begin{equation}\label{eq:cusprs}
 \Dc_H(s)=\sum_{n\ge1}\frac{|\lambda_H(n)|^2}{n^s},\qquad
 \Ac_d(s)=\frac1{|\Ca_d|}\sum_{\fa\in\Ca_d}\Dc_{f_{\fa}}(s)
 \quad(\re s>1).
\end{equation}
Changing the representative translates $f_\fa$, leaving
$|\lambda_{f_\fa}(n)|$ unchanged. In particular $\Ac_N=\Dc_f$.
By Section~\ref{sec:rankin}, $\Ac_d$ has a simple pole at $1$ of
residue $R$. Write $B_d=\FP_{s=1}\Ac_d(s)$ for its constant Laurent
coefficient and $\geu$ for Euler's constant.

\begin{theorem}\label{th:main}
For $d\mid N$ put
\begin{equation}\label{eq:shift}
 D_d=\frac{B_N+B_d}{2}
       +R\left(\frac12\log w_d-\log(2\pi)-\geu\right).
\end{equation}
For every $\eps>0$, as $c\to\infty$ through all positive integers,
\begin{equation}\label{eq:variance}
 \begin{split}
 \Var_c(X_c)&=R\log c+D_{(c,N)}+O_{f,\eps}(c^{-1/72+\eps}),\\
 \Var_c(Y_c)&=R\log c+D_{(c,N)}+O_{f,\eps}(c^{-1/72+\eps}).
 \end{split}
\end{equation}
If $(d,N/d)=1$, then $B_d=B_N$ and
\begin{equation}\label{eq:exact}
 D_d=B_N+R\left(\frac12\log(N/d)-\log(2\pi)-\geu\right).
\end{equation}
\end{theorem}

The error in \eqref{eq:variance} is uniform in the factorisation of
$c$, including at primes dividing $N$. The width alone does not
determine the shift. At level $45$, $w_{15}=w_{45}=1$ but
$D_{15}-D_{45}=-(3/8)R\log 3$. Theorem~\ref{th:twist} in
Section~\ref{sec:twist} gives the same difference for types $3e$
and $9e$ for twists modulo $3$ from level $3M$, with $3\nmid M$ and $e\mid M$.

\begin{corollary}[Mazur--Rubin variance shift]\label{cor:MR}
Let $E/\Q$ have conductor $N$, associated newform $f$ and real
period $\Omega_E$. In the normalisation of \cite{MR}, for each $d\mid N$,
\begin{equation*}
 \lim_{\substack{c\to\infty\\(c,N)=d}}
 \left(\Var_c([a/c]_E)-\frac R{\Omega_E^2}\log c\right)
 =\frac{D_d}{\Omega_E^2}.
\end{equation*}
\end{corollary}

\begin{proof}
Since $f$ has real Fourier coefficients, $Z_c(-a)=\overline{Z_c(a)}$,
so \cite[p.~4]{MR} gives
$[a/c]_E=(Z_c(a)+Z_c(-a))/(2\Omega_E)=X_c/\Omega_E$. The claim follows
from Theorem~\ref{th:main} with $\eps<1/72$.
\end{proof}

In \cite[(1.2)]{PR}, the symbol attached to $\re(f(z)\dd z)$ is $iY_c$,
whose centred square has expectation $-\Var_c(Y_c)$, so the constants
of \cite[Conjecture~1.2]{PR} are $-R$ and $-D_d$. We match the
symmetric square convention in Section~\ref{sec:constants}.

\subsection{The two ranges of the off-diagonal}
For $d=(c,N)$ put $Q=w_dc^2$. Lemma~\ref{lem:afe} in
Section~\ref{sec:cusps} splits the product of two twists into sums of
lengths $Qc^{1/36}$ and $Qc^{-1/36}$. Only the shorter sum involves
a cusp varying with $a$, and counting solutions of a congruence suffices
there. On the longer side we apply the shifted convolution estimate
of \cite[Proposition~2.26]{BFK} directly to the coefficients of $f$.

When the ratio of the variables exceeds $c^{11/12}$, we apply Voronoi
summation to the longer variable. Lifting the inverse of $a$ from
modulus $c$ to $(N/d)c$ separates the cusp from the additive phase.
Its residue modulo a divisor of $N$ fixes the cusp. Averaging over the
complementary factor gives a complete Kloosterman sum of modulus
comparable to $c$, with both variables of length at most $c^{5/9+o(1)}$.
We use Blomer and Pascadi \cite[Theorem~1.1]{BP} in this range.
Appendix~\ref{app:alternative} gives an alternative based on
Mili\'cevi\'c, Qin and Wu \cite[Theorem~1.1]{MQW}.

\section{Cusps and additive twists}\label{sec:cusps}

For a real matrix $M$ with $\det M>0$, we use the slash action
\begin{equation*}
 (H|_2M)(z)=\det(M)(M_{21}z+M_{22})^{-2}H(Mz),
\end{equation*}
and set $U_r=\left(\begin{smallmatrix}1&0\\r&1\end{smallmatrix}\right)$
and $T_t=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$.
For fixed $c$, put
\begin{equation}\label{eq:parameters}
 d=(c,N),\qquad \ell=N/d,\qquad h=(d,\ell),\qquad
 w_d=\ell/h.
\end{equation}
A bar over a unit in a congruence or an additive character denotes
its inverse for the indicated modulus. We take $\U_1$ to be the trivial
group and set $\e_b(t)=\e(t/b)$. At $1/r$ we use $U_r$ in place of
$\gamma_\fa$, so that $f_{1/r}(z)=w_d(f|_2U_r)(w_dz)$ if $(r,N)=d$.

\begin{lemma}\label{lem:lift}
Factor the modulus of the lift as
\begin{equation}\label{eq:factor}
 \ell c=Aq,\qquad A=\prod_{p\mid\ell}p^{v_p(N)}.
\end{equation}
Then $N\mid\ell c$, $A\mid N$, $(A,q)=1$ and $q\asymp_N c$.
Choose $u$ uniformly in $\U_{\ell c}$ and take $a\equiv\bar u\pmod c$.
The class of $a$ is uniform in $\U_c$. For any nonzero $r$ satisfying
\begin{equation}\label{eq:coset}
 r\equiv c\bar u\pmod N
 \qquad\text{or, equivalently,}\qquad
 d\mid r,\quad r/d\equiv(c/d)\bar u\pmod\ell ,
\end{equation}
we have
\begin{equation*}
 f|_2\begin{pmatrix}a&(au-1)/c\\ c&u\end{pmatrix}=f|_2U_r.
\end{equation*}
The expansion $f_{1/r}$ depends only on $u\bmod A$, and the cusp
$1/r$ is uniform in $\Ca_d$.
\end{lemma}

\begin{proof}
Since $\ell c=N(c/d)$ and $(c/d,\ell)=1$, $A$ is the full part of
$\ell c$ supported on the primes dividing $\ell$. Thus $(A,q)=1$,
and $q\asymp_N c$ since $A\mid N$. Inversion and reduction from
$\U_{\ell c}$ to $\U_c$ preserve uniformity. Multiplying the displayed
matrix on the right by $U_r^{-1}$ gives lower left entry $c-ur$,
which is divisible by $N$ by \eqref{eq:coset}. This proves the slash
identity. Since $U_N\in\Gamma$, the expansion depends only on
$r\bmod N$. By \eqref{eq:coset} this class is determined by
$u\bmod\ell$, and $r/d$ is uniform in $\U_\ell$ because $\ell\mid A$.

The action of $\Gamma$ multiplies the denominator of a reduced fraction
by a unit modulo $N$ and thus preserves $(c,N)$. The same matrix
calculation for any such fraction shows that its cusp has a
representative $U_r\infty$ with $(r,N)=d$. The lower left entry
of $U_rT_jU_r^{-1}$ is $-jr^2$, so its width is $N/(N,r^2)=w_d$. Two
representatives $U_r\infty$ and $U_{r'}\infty$ are $\Gamma$-equivalent
if and only if $U_rT_jU_{r'}^{-1}\in\Gamma$ for some $j\in\Z$, or
equivalently
\begin{equation*}
 jrr'\equiv r-r'\pmod N .
\end{equation*}
As $(rr',N)=dh$, this congruence is soluble precisely when
$r/d\equiv r'/d\pmod h$. The cusps in $\Ca_d$ are thus parametrised by
$\U_h$, and the uniform measure on $\U_\ell$ induces the uniform
measure on these $\ph(h)$ cusps. Equivalent representatives satisfy
$U_{r'}\in\Gamma U_rT_j$, so $f_{1/r}$ and $f_{1/r'}$ differ only by
translation by $j/w_d$.
\end{proof}

Each $f_{1/r}$ lies in $S_2(\Gamma_1(Nw_d))$. Conjugating
$\left(\begin{smallmatrix}a'&b'\\c'&d'\end{smallmatrix}\right)\in\Gamma_1(Nw_d)$
by $U_r\diag(w_d,1)$ gives an integral matrix whose lower left entry is
$c'/w_d+r(a'-d')-r^2w_db'\equiv0\pmod N$, and cuspidality is preserved
because the change of variable maps $\Q\cup\{\infty\}$ to itself.
Decomposing $f_{1/r}$ by Dirichlet character and into oldforms and
newforms, we deduce from Deligne's bound and the local bounds at the
level that
\begin{equation}\label{eq:coeff}
 |\lambda_H(n)|\ll_{f,\eps} n^\eps\qquad(H=f\ \text{or}\ f_{1/r}).
\end{equation}
Only finitely many such expansions arise for fixed $N$, and
Lemma~\ref{lem:lift} together with the translation invariance in
\eqref{eq:cusprs} gives
\begin{equation}\label{eq:dualaverage}
 \frac1{\ph(A)}\sum_{u\in\U_A}\Dc_{f_{1/r}}(s)=\Ac_d(s).
\end{equation}

\subsection{The functional equation}
For $t\in\Q$ write $L_H(z,t)=\sum_{n\ge1}\lambda_H(n)\e(nt)n^{-z}$
when $\re z>1$. Termwise integration for $\re s>1/2$ gives
\begin{equation*}
 (2\pi)^{-s}\Gamma(1+s)L_H(\half+s,t)
 =2\pi\int_0^\infty H(t+iy)y^s\dd y .
\end{equation*}
Exponential decay at both cusps makes the integral entire and bounded
on closed vertical strips. In particular $L_f(\half,a/c)=Z_c(a)$.
The matrix in Lemma~\ref{lem:lift} sends $-u/c+i/(c^2y)$ to $a/c+iy$.
With $Q=w_dc^2$ this gives
\begin{equation*}
 f(a/c+iy)=-\frac1{Qy^2}
 f_{1/r}\left(-\frac{hu}{\ell c}+\frac{i}{Qy}\right),
\end{equation*}
since $h/\ell=1/w_d$. Substitution of $1/(Qy)$ for $y$ in the
integral gives
\begin{equation}\label{eq:fe}
 \Gamma(1+s)L_f(\half+s,a/c)
 =-\left(\frac{4\pi^2}{Q}\right)^s
 \Gamma(1-s)L_{f_{1/r}}(\half-s,-hu/(\ell c)).
\end{equation}

\subsection{An asymmetric approximate functional equation}
The weight in both sums is
\begin{equation*}
 W(v)=\intline{2}e^{s^2}\Gamma(1+s)^2(4\pi^2 v)^{-s}\frac{\dd s}{s},
\end{equation*}
where $(b)$ denotes the vertical line $\re s=b$ oriented upwards.
Shifting the contour to the right for $v\ge1$ and to $\re s=-1/4$ for
$0<v<1$ gives, for every integer $j\ge0$ and every $B>0$,
\begin{equation}\label{eq:Wbound}
 (v\partial_v)^j W(v)\ll_{j,B}(1+v)^{-B}.
\end{equation}

\begin{lemma}\label{lem:afe}
For every real $\delta$, either sign $\sigma=\pm1$ and every lift
in Lemma~\ref{lem:lift} we have
\begin{equation}\label{eq:afe}
 \begin{split}
 &\sum_{m,n\ge1}\frac{\lambda_f(m)\lambda_f(n)}{\sqrt{mn}}
       \e_c((m+\sigma n)a) W\left(\frac{mn}{Qc^{2\delta}}\right)\\
 &\quad+\sum_{m,n\ge1}
 \frac{\lambda_{f_{1/r}}(m)\lambda_{f_{\sigma/r}}(n)}{\sqrt{mn}}
 \e_{\ell c}(-h(m+\sigma n)u) W\left(\frac{mn}{Qc^{-2\delta}}\right)\\
 &\qquad=\begin{cases}
 Z_c(a)^2&\text{if }\sigma=1,\\
 |Z_c(a)|^2&\text{if }\sigma=-1.
 \end{cases}
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
By absolute convergence the first sum in \eqref{eq:afe} is
\begin{equation*}
 \intline{2}e^{s^2}\left(\frac{Qc^{2\delta}}{4\pi^2}\right)^s
 \Gamma(1+s)^2L_f(\half+s,a/c)L_f(\half+s,\sigma a/c)\frac{\dd s}{s}.
\end{equation*}
When we shift to $\re s=-2$, the residue at $s=0$ is the right-hand
side of \eqref{eq:afe}, since $Z_c(-a)=\overline{Z_c(a)}$.
The lift for $\sigma a$ is $\sigma u$, with cusp $\sigma/r$.
The identity $f_{-1/r}(z)=\overline{f_{1/r}(-\bar z)}$ follows
from the formula for $U_r$ and the reality of the coefficients of $f$.
Applying \eqref{eq:fe} twice and replacing $s$ by $-s$ gives the
negative of the second sum, since
$(Qc^{2\delta}/(4\pi^2))^{-s}(4\pi^2/Q)^{-2s}=(Qc^{-2\delta}/(4\pi^2))^s$.
As $c\ge2$, the two lengths range over all positive pairs with product $Q^2$.
\end{proof}

\section{Rankin--Selberg series at the cusps}\label{sec:rankin}

Let $\Gamma_\fa$ be the stabiliser in $\Gamma$ of the chosen
representative of $\fa$. For $\re s>1$ put
\begin{equation*}
 \Ec_d(z,s)=\frac1{\ph(h)}\sum_{\fa\in\Ca_d}
 \sum_{\gamma'\in\Gamma_{\fa}\backslash\Gamma}
 \big(\im(\sigma_{\fa}^{-1}\gamma' z)\big)^s.
\end{equation*}
Unfolding against $F$ at $\fa$ gives
\begin{equation*}
 \sum_{n\ge1}|a_{f_\fa}(n)|^2\int_0^\infty e^{-4\pi ny}y^s\dd y
 =\frac{\Gamma(s+1)}{(4\pi)^{s+1}}\Dc_{f_\fa}(s).
\end{equation*}
Averaging over $\Ca_d$ therefore gives
\begin{equation}\label{eq:unfold}
 \int_{\Gamma\backslash\HH} F(z)\Ec_d(z,s)\dd\mu(z)
 =\frac{\Gamma(s+1)}{(4\pi)^{s+1}}\Ac_d(s).
\end{equation}

\begin{lemma}\label{lem:rs}
In $\re s>1/2$ the series $\Ac_d(s)$ has meromorphic continuation
with a single simple pole at $s=1$, of residue $R$. Away from a
neighbourhood of the pole it has at most exponential growth on closed
vertical strips in this half-plane.
\end{lemma}

\begin{proof}
For $z=x+iy$ we first show that
\begin{equation}\label{eq:bottom}
 \Ec_d(z,s)=\frac{w_d^{-s}}{2\ph(h)}
 \sum_{\substack{(m,n)\in\Z^2,\ (m,n)=1\\(m,N)=d}}
 \frac{y^s}{|mz+n|^{2s}}.
\end{equation}
The bottom row $(m,n)$ of $\gamma_\fa^{-1}\gamma'$ is primitive and
satisfies $(m,N)=d$, since the inverse matrix sends $\infty$ to $-n/m$
(interpreted as $\infty$ when $m=0$). Conversely, completing a
primitive pair $(m,n)$ with $(m,N)=d$ to $M\in\SL_2(\Z)$ determines
$\fa$ as the cusp of $M^{-1}\infty$, so
$M\in\{\pm T_j:j\in\Z\}\gamma_\fa^{-1}\Gamma$. Two elements of
$\gamma_\fa^{-1}\Gamma$ have the same bottom row up to sign precisely
when their $\Gamma$-factors represent the same coset in
$\Gamma_\fa\backslash\Gamma$. The sign ambiguity accounts for the
factor $1/2$, and the scaling matrix contributes $w_d^{-s}$.

Let $E(z,s)$ be the level-one Eisenstein series, given by half the
sum of $y^s/|mz+n|^{2s}$ over all primitive pairs. For any $L\ge1$,
\begin{equation}\label{eq:finite}
 \frac12\sum_{\substack{(m,n)=1\\L\mid m}}\frac{y^s}{|mz+n|^{2s}}
 =\frac{L^{-s}}{\prod_{p\mid L}(1-p^{-2s})}
   \sum_{j\mid L}\frac{\mu(j)}{j^s}E((L/j)z,s).
\end{equation}
Indeed, insert $\sum_{k\mid(m,n)}\mu(k)$ to detect primitivity. With
$j=(L,k)$, division of both coordinates by $k$ leaves the first
divisible by $L/j$. The sum over the resulting nonzero pairs,
including the factor $1/2$, is $(L/j)^{-s}\zeta(2s)E((L/j)z,s)$.
Summing $\mu(k)k^{-2s}$ with $(L,k)=j$ gives \eqref{eq:finite}.
To recover \eqref{eq:bottom}, take $L=dt$, sum with weights
$\mu(t)$ over $t\mid\ell$ and multiply by $w_d^{-s}/\ph(h)$.
Indeed $d\mid m$ and $(m/d,\ell)=1$ are equivalent to $(m,N)=d$.

The quadratic form $|mz+n|^2/y$ has determinant one and is integrally
equivalent to its dual. Poisson summation gives
\begin{align*}
 \pi^{-s}\Gamma(s)\zeta(2s)E(z,s)
 &=\frac{1}{2(s-1)}-\frac{1}{2s}\\
 &\quad+\frac12\int_1^\infty
 \sum_{(m,n)\ne(0,0)}e^{-\pi t|mz+n|^2/y}
       (t^{s-1}+t^{-s})\dd t .
\end{align*}
The integral is entire in $s$ and grows at most polynomially in the
cusp height on each fixed strip. On the usual fundamental domain this
follows from $|mz+n|^2\gg m^2+n^2$ and
$e^{-v}\ll_B v^{-B}$. At any cusp of $\Gamma$ the same bound holds
for the finitely many arguments $(L/j)z$ in \eqref{eq:finite}.
In fact, after choosing a cusp representative $M\in\SL_2(\Z)$,
one can left multiply $\diag(L/j,1)M$ by an element of $\SL_2(\Z)$
to obtain an upper triangular matrix. This changes the local height
by a fixed factor. The exponential decay of $F$ justifies continuation
under the integral in \eqref{eq:unfold}. Stirling's formula and the
absolute convergence of $1/\zeta(2s)$ on $\re s>1/2$ give the stated
vertical growth.

Since $E(z,s)$ has residue $3/\pi$ at $1$, the residue in
\eqref{eq:finite} is $(3/\pi L)\prod_{p\mid L}(1+p^{-1})^{-1}$.
After summation with weights $\mu(t)$ over $t\mid\ell$, the factor
at $p^a\Vert N$ is
$p/(p+1)$ if $p\nmid d$, $(p-1)p^{-i}/(p+1)$ if $p^i\Vert d$ with
$0<i<a$, and $p^{1-a}/(p+1)$ if $p^a\mid d$.
These are precisely the local factors of
$w_d\ph(h)N^{-1}\prod_{p\mid N}(1+p^{-1})^{-1}$.
Hence $\Ec_d(z,s)$ has residue $1/\vol(\Gamma\backslash\HH)$
at $s=1$. Taking residues in \eqref{eq:unfold} proves the lemma.
\end{proof}

\section{The diagonal and the first moment}\label{sec:diagonal}

We now restrict the lengths in \eqref{eq:afe} to the range
\begin{equation}\label{eq:lengths}
 0<\delta\le1/72,\qquad Qc^{\pm2\delta}=w_dc^{2\pm2\delta}.
\end{equation}
The main proof takes $\delta=1/72$ in Section~\ref{sec:long},
and Appendix~\ref{app:alternative} takes $\delta=1/400$.
Only $\sigma=-1$ admits a diagonal $m+\sigma n=0$. Averaging
over $u\in\U_{\ell c}$ and using \eqref{eq:dualaverage} gives,
with the upper sign and $j=N$ for the original sum and the lower
sign and $j=d$ for the dual sum,
\begin{align*}
 &\intline{1} e^{s^2}\Gamma(1+s)^2
       \left(\frac{Qc^{\pm2\delta}}{4\pi^2}\right)^s
       \Ac_j(1+2s)\frac{\dd s}{s}\\
 &\quad=\frac R2\log Q\pm R\delta\log c+B_j
       -R(\geu+\log(2\pi))+O_f(c^{-(1-\delta)/4}).
\end{align*}
Here Lemma~\ref{lem:rs} and the Gaussian factor allow us to shift the
contour to $\re s=-1/8$, and the residue at the double pole $s=0$
follows from $\Ac_j(1+2s)=R/(2s)+B_j+O_f(s)$ and
$\Gamma(1+s)^2=1-2\geu s+O(s^2)$.

The logarithmic terms sum to $R\log Q=2R\log c+R\log w_d$.
It follows from \eqref{eq:shift} and \eqref{eq:afe} that the averaged
off-diagonal contributions for the two signs are
\begin{equation}\label{eq:moments}
 \begin{cases}
 \E_c |Z_c|^2-2R\log c-2D_d+O_f(c^{-(1-\delta)/4})
      &\text{if }\sigma=-1,\\
 \E_c Z_c^2 &\text{if }\sigma=1.
 \end{cases}
\end{equation}

For the first moment we obtain a finite formula which recovers the
bound of \cite[Lemma~8.3]{PR}. Write
$C_b(n)=\sum_{a\in\U_b}\e_b(an)=\sum_{r\mid(b,n)}r\mu(b/r)$ for the
Ramanujan sum. The Hecke identity
\begin{equation*}
 \lambda_f(bm)=\sum_{\substack{r\mid(b,m)\\(r,N)=1}}
 \mu(r)\lambda_f(b/r)\lambda_f(m/r)
\end{equation*}
gives, for $\re z>1$,
\begin{align*}
 \E_c L_f(z,a/c)
 &=\frac{1}{\ph(c)}\sum_{n\ge1}\lambda_f(n)C_c(n)n^{-z}\\
 &=\frac{L_f(z,0)}{\ph(c)}\sum_{b\mid c} b^{1-z}\mu(c/b)
     \sum_{\substack{r\mid b\\(r,N)=1}}\mu(r)r^{-z}\lambda_f(b/r).
\end{align*}
Analytic continuation to $z=1/2$, together with \eqref{eq:coeff}, gives
\begin{equation}\label{eq:mean}
 \E_c Z_c=\frac{L_f(1/2,0)}{\ph(c)}
          \sum_{\substack{ktr=c\\(r,N)=1}}\mu(t)\mu(r)a_f(k)
       \ll_{f,\eps} c^{-1/2+\eps}.
\end{equation}
By the symmetry $Z_c(-a)=\overline{Z_c(a)}$, we have
$\E_c Y_c=\E_c(X_cY_c)=0$, so the covariance matrix is diagonal for
every $c$. Because $2X_c^2=|Z_c|^2+\re(Z_c^2)$ and
$2Y_c^2=|Z_c|^2-\re(Z_c^2)$, it remains to prove the following bound.

\begin{proposition}\label{prop:off}
Take $\delta=1/72$ in \eqref{eq:lengths}. For either sign, the
contribution of all terms with $m+\sigma n\ne0$ in \eqref{eq:afe},
averaged over $u\in\U_{\ell c}$, is $O_{f,\eps}(c^{-1/72+\eps})$.
\end{proposition}

\section{Counting congruences and estimating shifted sums}\label{sec:shifts}

We prove Proposition~\ref{prop:off} of Section~\ref{sec:diagonal}
here and in Section~\ref{sec:long}. Fix a small $\eta>0$.
Implied constants may depend on $f,\eta$. The absolute constant in
$c^{O(\eta)}$ accounts for divisor and coefficient bounds, truncations
and logarithms.

\subsection{Removing the shorter sum}
Split the sums into dyadic blocks $m\asymp X$, $n\asymp Y$ with
smooth cutoffs supported in $[1/2,2]$. We may take $1\le X\le Y$,
since the original coefficients are real and Ramanujan sums are
even. On the dual side we take absolute values after averaging the
phase. By \eqref{eq:coeff} and \eqref{eq:Wbound} each block is
\begin{equation*}
 \ll_B (XY)^{1/2+\eta}
 \left(1+\frac{XY}{Qc^{\pm2\delta}}\right)^{-B},
\end{equation*}
with the upper sign on the original side and the lower on the dual.
Taking $B>30/\eta$, the blocks with $XY>Qc^{\pm2\delta+\eta}$ cost
$O(c^{-10})$ in total. There remain $O_f(\log^2 c)$ blocks.

If $m+\sigma n\ne0$, every positive divisor $b$ of $m+\sigma n$ is
at most $4Y$. For fixed $m$ there are then $O(1+Y/b)=O(Y/b)$
choices of $n$ in the required residue class. Hence for $s\asymp_N c$,
\begin{equation}\label{eq:count}
 \frac{1}{\ph(s)\sqrt{XY}}
 \sum_{\substack{m\asymp X,\ n\asymp Y\\m+\sigma n\ne0}}
 |C_s(m+\sigma n)|
 \ll \frac{1}{\ph(s)\sqrt{XY}}\sum_{b\mid s} b\frac{XY}{b}
 \ll c^\eta\frac{\sqrt{XY}}{c}.
\end{equation}
On the original side the phase average is $C_c(m+\sigma n)/\ph(c)$.
On the dual side fix $u\bmod A$, which fixes the coefficients by
Lemma~\ref{lem:lift}. By the Chinese remainder theorem the phase
splits into
\begin{equation*}
 \e_A(-\bar q h(m+\sigma n)u)\,
 \e_q(-\bar A h(m+\sigma n)u).
\end{equation*}
The first factor is fixed and the second averages to
$C_q(m+\sigma n)/\ph(q)$ over $\U_q$, since $(hA,q)=1$.
Thus \eqref{eq:count} applies with $s=q$.
As $XY\le w_dc^{2-2\delta+\eta}$ on the dual side, \eqref{eq:coeff}
and \eqref{eq:count} bound all dual off-diagonal terms and the original
ones with $XY\le c^{2-2\delta}$ by $O(c^{-\delta+O(\eta)})$ in total.
We are left with the original blocks satisfying
\begin{equation}\label{eq:range}
 c^{2-2\delta}<XY\le w_dc^{2+2\delta+\eta}.
\end{equation}

\subsection{Separation of the weights}
Multiply $W(XYe^z/(Qc^{2\delta}))$ by a fixed smooth function of compact
support equal to one for $|z|\le\log 4$. Apply Fourier inversion at
$z=\log(m/X)+\log(n/Y)$. By \eqref{eq:Wbound} the transform is
$O_B((1+|t|)^{-B})$ for all $B>0$, uniformly in $XY/(Qc^{2\delta})$.
Apart from $(XY)^{-1/2}$ the weights
are now $V_1(m/X)V_2(n/Y)$, with $V_i(v)$ a fixed cutoff times
$v^{-1/2+it}$. Each derivative grows at most polynomially in $t$,
which the rapid decay of the transform absorbs.

\subsection{A shifted convolution estimate}
We need all $b\mid c$, even when $(b,N)>1$.

\begin{lemma}\label{lem:shifted}
Let $1\le X\le Y$ and let $V_1,V_2$ be smooth functions supported
in $[1/2,2]$. For every integer $b\ge1$ and either sign,
\begin{equation}\label{eq:shifted}
 \begin{split}
 &\sum_{\substack{m+\sigma n\equiv0\pmod b\\m+\sigma n\ne0}}
 \lambda_f(m)\lambda_f(n)V_1(m/X)V_2(n/Y)\\
 &\quad\ll_{f,\eta,V_i}(bY)^\eta
 \left[
 \left(\frac{Y}{b^{1/2}}+\frac{Y^{3/4}X^{1/4}}{b^{1/4}}\right)
 \left(1+\frac{(XY)^{1/4}}{b^{1/2}}\right)
 +\frac{X^{3/2+7/64}}{b}
 \right].
 \end{split}
\end{equation}
The implied constant is bounded by a constant depending on $f,\eta$
times a product of finitely many smoothness norms of the weights.
\end{lemma}

\begin{proof}
This is \cite[Proposition~2.26]{BFK} with $f_1=f_2=f$,
$\ell_1=\ell_2=1$, and $(M,N,q)$ replaced by $(X,Y,b)$. When
$\sigma=+1$, any omitted terms $m=n$ require $X\asymp Y$ and
$b\mid 2m$, so they may be restored at cost
$O_{f,\eta,V_i}(X^{1+2\eta}/b)$.

The prime modulus convention of \cite[Remark~1.5]{BFK} concerns
the family of twists. In \cite[\S2.7]{BFK} the shift parameter
$q\ge1$ corresponds to $d$ in \cite[Proposition~7]{BM}.
We trace its role in the fixed level argument of \cite[pp.~51--52]{BFK},
using the numbering of the arXiv versions.

For $Y\le20X$, there are $O(X/b)$ nonzero shifts $jb$ in the support,
and the single-shift estimate $O_{f,\eta,V_i}(X^{1/2+7/64+\eta})$ in
the first paragraph of the proof of \cite[Proposition~2.26]{BFK}
produces the last term of \eqref{eq:shifted}.

For $Y>20X$, the circle method in \cite[(7.1)--(7.14)]{BM} uses
auxiliary moduli. As in \cite{BFK}, take the large parameter to be
$(YN^2)^{1000}$ and restrict those moduli to multiples of $N^2$.
The lower bound in \cite[(7.6)]{BM} then contains the fixed factor
$\ph(N^2)/N^4$. Both Voronoi formulae apply at multiples of the level
and Kuznetsov's formula has level $N^2$. So far $b$ enters only
through the shift $jb$. For the sum sign see \cite[\S14]{BM}.

Take the auxiliary integer in \cite[(8.1)]{BM} to be $\operatorname{lcm}(b,N)$.
Let $D$ be the largest divisor of $b|j|$ supported on the primes
dividing $bN$. Then $b\mid D$, and $b|j|/D$ is coprime to $N^2D$.
The spectral large sieve \cite[Theorem~8]{BM} therefore applies with
$(\ell,s)=(N^2,D)$. Both $(N^2,D)$ and the extra divisors arising
from oldforms divide $N^2$. Thus, up to fixed
constants and factors $(bY)^{O(\eta)}$, the two bounds in
\cite[(8.12), (8.15)]{BM} become
\begin{align*}
 &\frac{Y}{D^{1/2}}+\frac{Y^{5/4}X^{1/4}}{D}
  +\frac{Y^{3/4}X^{1/4}}{D^{1/4}}+\frac{YX^{1/2}}{D^{3/4}}
  +\frac{YX^{1/2}}{D},\\
 &D^{7/64}\left(\frac{X^{1/4}Y^{3/4}}{D^{1/2}}+
                   \frac{X^{3/4}Y^{3/4}}{D}\right).
\end{align*}
Since $7/64\le1/4$ and $X\le Y$, the third and fourth terms on the
first line dominate the two terms on the second, respectively.
Each term decreases with $D$, so we may bound it at $D=b$.
As $D\le b|j|\le4Y$, the number of possible $D$ is at most
\begin{equation*}
 (4Y)^\eta\prod_{p\mid bN}(1-p^{-\eta})^{-1}
 \ll_{N,\eta}(bY)^\eta .
\end{equation*}
Here we summed $(4Y/D)^\eta$ over integers supported on these primes
and used $(1-p^{-\eta})^{-1}\le p^\eta$ for sufficiently large $p$.
Rescaling $\eta$ gives \eqref{eq:shifted}.
In particular the argument permits composite $b$ with $(b,N)>1$.

For uniformity in the weights, divide the sum in \eqref{eq:shifted}
by its explicit bound, including $(bY)^\eta$. On the
Fr\'echet space of smooth functions supported in $[1/2,2]$, the
resulting bilinear forms are continuous and pointwise bounded.
For fixed $V$ the uniform boundedness principle gives an integer
$k\ge1$ such that $|T(V,W)|\le k\|W\|_{C^k}$ for every such form $T$
and all $W$. For each $k$ the set of these $V$ is closed.
By Baire's theorem one of the sets has nonempty interior. Taking
differences and rescaling gives
$|T(V,W)|\ll\|V\|_{C^l}\|W\|_{C^k}$ for some $l,k$, uniformly in $T$.
\end{proof}

\subsection{The range of moderate ratios}
Expanding $C_c(m+\sigma n)$ gives the sum in \eqref{eq:shifted}
with multiplier $b\mu(c/b)/(\ph(c)\sqrt{XY})$ for each $b\mid c$.
After multiplication by $b$, all powers of $b$ in the bound are
nonnegative. Using $b\le c$, summing over $b\mid c$ and integrating
over $t$, we find that the block is
\begin{equation}\label{eq:moderate}
 \ll c^{O(\eta)}
 \left[
 \left(\left(\frac{Y}{cX}\right)^{1/2}+
             \left(\frac{Y}{cX}\right)^{1/4}\right)
 \left(1+\frac{(XY)^{1/4}}{c^{1/2}}\right)
 +\frac{X^{1+7/64}}{c\sqrt Y}
 \right].
\end{equation}
When $Y/X\le c^{1-6\delta}$, the first two factors in the product are
$O(c^{-3\delta/2})$ and $O_N(c^{\delta/2+\eta/4})$, respectively. We
also have $X\ll_N c^{1+\delta+\eta/2}$, so the final term is
\begin{equation*}
 \ll_N c^{-1+(1+\delta+\eta/2)(1/2+7/64)}\ll c^{-1/3}.
\end{equation*}
Every block in this range therefore contributes $O(c^{-\delta+O(\eta)})$.

\section{The unbalanced range}\label{sec:long}

Suppose now that $Y/X>c^{1-6\delta}$. Together with \eqref{eq:range},
this implies
\begin{equation}\label{eq:unbalanced}
 X\ll_N c^{1/2+4\delta+\eta/2},\qquad Y>c^{3/2-4\delta}.
\end{equation}
For large $c$ the supports of $m$ and $n$ are disjoint, so the full
average of a block coincides with its off-diagonal part for either
sign. We apply Voronoi summation in $n$ alone.

\begin{lemma}\label{lem:voronoi}
For $V\in C_c^\infty((0,\infty))$ put
$\widehat V(z)=\int_0^\infty V(v)v^{z-1}\dd v$ and
\begin{equation*}
 \Jc_V(t)=\intline{5/4} \widehat V(1-s)(2\pi)^{1-2s}
 \frac{\Gamma(s+1/2)}{\Gamma(3/2-s)}t^{-s}\dd s.
\end{equation*}
In the notation of Lemma~\ref{lem:lift} one has
\begin{equation}\label{eq:voronoi}
 \sum_{n\ge1}\lambda_f(n)\e_c(\sigma na)V(n/Y)
 =-\frac{Y}{\sqrt Q}\sum_{j\ge1}\lambda_{f_{\sigma/r}}(j)
       \e_{\ell c}(-\sigma hju)\Jc_V(jY/Q).
\end{equation}
For every $B>0$, $\Jc_V(t)\ll_{V,B}(1+t)^{-B}$ for $t>0$.
For fixed support the bound uses only finitely many derivatives of $V$.
\end{lemma}

\begin{proof}
Apply \eqref{eq:fe} to $\sigma a$ with lift $\sigma u$. This gives
\begin{equation*}
 L_f(z,\sigma a/c)=-Q^{1/2-z}(2\pi)^{2z-1}
 \frac{\Gamma(3/2-z)}{\Gamma(1/2+z)}
 L_{f_{\sigma/r}}(1-z,-\sigma hu/(\ell c)).
\end{equation*}
On $\re z=5/4$ and $\re z=-1/4$, absolute convergence on the
appropriate side and Stirling's formula give polynomial growth.
In the intervening strip the Mellin integral in
Section~\ref{sec:cusps} gives at most exponential growth for $L_f$.
The Phragm\'en--Lindel\"of principle then gives polynomial growth there.
We only need this bound for fixed $a/c$.

Mellin inversion expresses the left-hand side of \eqref{eq:voronoi}
as the integral of $\widehat V(z)Y^zL_f(z,\sigma a/c)$ on $\re z=5/4$
with measure $\dd z/(2\pi i)$. Moving to $\re z=-1/4$ and applying
the functional equation, we put $s=1-z$. Now
$Y^zQ^{1/2-z}=(Y/\sqrt Q)(Q/Y)^s$, so expanding the dual series
gives \eqref{eq:voronoi}.

The line in the transform may be shifted to $\re s=0$ for $t\le1$
and to $\re s=B$ for $t>1$. The gamma quotient grows polynomially
on these lines. Repeated integration by parts in $\widehat V$ proves
the stated bound.
\end{proof}

By \eqref{eq:unbalanced}, both the original $m$-sum and the
truncated dual sum over $jY\le Qc^\eta$ fit in the interval $[1,H]$ with
\begin{equation}\label{eq:dual-length}
 H=\left\lceil\max\{2X,Qc^\eta/Y\}\right\rceil
       \ll_N c^{1/2+4\delta+\eta}.
\end{equation}
For $jY>Qc^\eta$, half the decay in Lemma~\ref{lem:voronoi}
gives a factor $c^{-\eta B/2}$. Summing with the other half bounds
the tail, before the factor $Y/\sqrt Q$, by
\begin{equation*}
 O_{V_2,B}\big(c^{-\eta B/2}(1+Q/Y)^{1+\eta}\big).
\end{equation*}
Taking $B$ sufficiently large in terms of $\eta$ gives a total error
$O(c^{-10})$ after summation over $m$, restoration of the outside
factors and Fourier inversion. If $Y>Qc^\eta$ this removes the
entire block.

\subsection{The complete sum}
For integers $s,t$, define the unnormalised Kloosterman sum
\begin{equation*}
 S(s,t;q)=\sum_{v\in\U_q}\e_q(sv+t\bar v).
\end{equation*}
By \eqref{eq:parameters} and \eqref{eq:factor},
$\e_c(ma)=\e_{\ell c}(\ell m\bar u)$ and $\ell c=Aq$. For a fixed
class of $u\bmod A$, the two phases give
\begin{equation}\label{eq:crt}
 \begin{split}
 &\frac1{\ph(q)}
 \sum_{\substack{v\in\U_{\ell c}\\v\equiv u\pmod A}}
          \e_{\ell c}(\ell m\bar v-\sigma hjv)\\
 &\quad=\e_A\big(\bar q(\ell m\bar u-\sigma hju)\big)
           \frac{S(-\sigma h\bar A j,\ell\bar A m;q)}{\ph(q)}\\
 &\quad=\e_A\big(\bar q(\ell m\bar u-\sigma hju)\big)
           \frac{S(-\sigma h\ell\bar A^2j,m;q)}{\ph(q)} .
 \end{split}
\end{equation}
The first equality in \eqref{eq:crt} follows from the Chinese
remainder theorem. For the second, multiply the variable modulo $q$
by $\ell\bar A$, a unit since $\ell\mid A$ and $(A,q)=1$.

At each Fourier parameter, the contribution for this class of $u$ is
therefore, up to the truncation error,
\begin{equation}\label{eq:bilinear}
 \begin{split}
 -\frac{Y}{\sqrt Q\sqrt{XY}\ph(q)}
 &\sum_{\substack{m\asymp X\\jY\le Qc^\eta}}
 \lambda_f(m)V_1(m/X)\lambda_{f_{\sigma/r}}(j)\Jc_{V_2}(jY/Q)\\
 &\quad{}\times\e_A\big(\bar q(\ell m\bar u-\sigma hju)\big)
                  S(-\sigma h\ell\bar A^2j,m;q).
 \end{split}
\end{equation}
The phase modulo $A$ separates in $m$ and $j$ and has modulus one.
Extend the two coefficient sequences by zero to $[1,H]$.
There are at most $2X$ and $Qc^\eta/Y$ nonzero entries, respectively.
By \eqref{eq:coeff} and Lemma~\ref{lem:voronoi}, each entry is
$O(c^{O(\eta)})$ up to a polynomial in the Fourier parameter.
Consequently the product of the two $\ell^2$ norms satisfies
\begin{equation}\label{eq:norm}
 \left(\sum_{m\asymp X}|\lambda_f(m)V_1(m/X)|^2\right)^{1/2}
 \left(\sum_{jY\le Qc^\eta}
 |\lambda_{f_{\sigma/r}}(j)\Jc_{V_2}(jY/Q)|^2\right)^{1/2}
 \ll c^{O(\eta)}\sqrt{\frac{XQ}{Y}},
\end{equation}
with the same convention on the Fourier parameter.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:off}]
Set $\delta=1/72$. By \eqref{eq:dual-length} and $q\asymp_N c$, we
have $H\ll_N q^{5/9+\eta}$, so $H\le q$ for large $c$. The final
sentence of \cite[Theorem~1.1]{BP} removes the condition $(j,m,q)=1$
when both intervals are $\{1,\ldots,H\}$. In terms of the
Euclidean operator norm, their estimate for any $a\in\U_q$ reads
\begin{equation}\label{eq:bp}
 \left\|\big(S(aj,m;q)\big)_{1\le j,m\le H}\right\|_{2\to2}
 \ll_\eta q^{1+\eta}
 \left(\frac{H^{1/8}}{q^{3/32}}+
       \frac{H^{5/16}}{q^{3/16}}+
       \frac{H^{2/3}}{q^{7/18}}\right).
\end{equation}
Substituting $H\ll_N q^{5/9+\eta}$ gives the three exponents $-7/288$,
$-1/72$ and $-1/54$, each up to $O(\eta)$. In \eqref{eq:bilinear}
we have $-\sigma h\ell\bar A^2\in\U_q$. Multiplying the operator
bound by \eqref{eq:norm}, using $q/\ph(q)\ll_\eta q^\eta$ and
averaging over $u\bmod A$, we obtain after Fourier inversion
\begin{equation}\label{eq:restore}
 \ll c^{-1/72+O(\eta)}\frac{Y}{\sqrt Q\sqrt{XY}}
       \sqrt{\frac{XQ}{Y}}=c^{-1/72+O(\eta)}.
\end{equation}
Combining \eqref{eq:count},
\eqref{eq:moderate} and \eqref{eq:restore}, summing the dyadic blocks
and choosing $\eta$ sufficiently small in terms of $\eps$ proves the
proposition.
\end{proof}

\begin{remark}
At $Y/X=c^{1-6\delta}$ the product in \eqref{eq:moderate}
is $O(c^{-3\delta/2+\delta/2+O(\eta)})$, matching the saving on the
dual side. Beyond this threshold \eqref{eq:dual-length} bounds both
lengths by $O_N(c^{1/2+4\delta+\eta})$. To save $c^\delta$ in the
second term of \eqref{eq:bp} we need
$3/16-(5/16)(1/2+4\delta)\ge\delta$, whence $\delta\le1/72$.
\end{remark}

\begin{proof}[Proof of the variance formula in Theorem~\ref{th:main}]
Inserting Proposition~\ref{prop:off} into \eqref{eq:moments} shows that
both $\E_c X_c^2$ and $\E_c Y_c^2$ equal
$R\log c+D_d+O_{f,\eps}(c^{-1/72+\eps})$. By \eqref{eq:mean},
subtracting the square of the mean changes either second moment by
$O_{f,\eps}(c^{-1+\eps})$, which proves \eqref{eq:variance}. The
exact-divisor formula \eqref{eq:exact} is established below.
\end{proof}

\section{The variance constants}\label{sec:constants}

\subsection{Atkin--Lehner symmetry}
A divisor $M$ of $N$ is exact if $(M,N/M)=1$. The involution at
$M$ acts on all denominator types, including the non-exact ones.

\begin{proposition}\label{prop:AL}
Let $M$ be an exact divisor of $N$ and put $d'=Md/(M,d)^2$.
Then for every $d\mid N$,
\begin{equation}\label{eq:AL}
 \Ac_{d'}(s)=\Ac_d(s),\qquad
 D_d-D_{d'}=\frac R2\log\frac{d'}{d}.
\end{equation}
\end{proposition}

\begin{proof}
Choose an Atkin--Lehner matrix
\begin{equation*}
 W_M=\begin{pmatrix}Ma_0&b\\ Nc&Me\end{pmatrix},\qquad
 Ma_0e-(N/M)bc=1.
\end{equation*}
It has determinant $M$, normalises $\Gamma$, and acts on $f$ by a
scalar of modulus one by newform theory \cite{AL}.

Take $x/y$ in lowest terms with $(y,N)=d$. Before cancellation,
$W_M(x/y)$ has numerator $Ma_0x+by$ and denominator $Ncx+Mey$.
For $p^a\Vert M$ put $i=v_p(d)$. The determinant relation makes
$b$ and $c$ units at $p$. If $i=0$ the numerator is a unit and
the denominator is divisible by $p^a$.
For $0<i<a$, the numerator and denominator have valuations $i$ and
$a$. For $i=a$ they have valuations at least $a$ and exactly $a$,
respectively. After cancellation the exponent in the new denominator,
truncated at $a$, is therefore $a-i$. At $p\mid N/M$ the matrix
is invertible modulo $p$ and upper triangular modulo $p^{v_p(N)}$,
so the truncated exponent is unchanged. This gives the asserted
bijection $\Ca_d\to\Ca_{d'}$.

Whenever $W_M$ sends $\fa$ to $\fb$, both $M^{-1/2}W_M\sigma_\fa$ and
$\sigma_\fb$ are scaling matrices for $\fb$. Up to left multiplication
by $\Gamma$, they therefore differ on the right by a matrix fixing
$\infty$ and normalising $\{\pm T_n:n\in\Z\}$, hence by a translation
and possibly a sign. The corresponding Fourier coefficients have equal
moduli, and averaging over the bijection $\Ca_d\to\Ca_{d'}$ proves
$\Ac_{d'}=\Ac_d$. Since $(d,N/d)=(d',N/d')$, the widths satisfy
$w_d/w_{d'}=d'/d$, and the second assertion follows from \eqref{eq:shift}.
\end{proof}

For an exact divisor $d$, taking $M=N/d$ in Proposition~\ref{prop:AL}
gives $d'=N$ and $w_d=N/d$. This proves \eqref{eq:exact} and completes
the proof of Theorem~\ref{th:main}.

\subsection{An integral formula}
Expanding \eqref{eq:unfold} at $s=1$ and using
$\Gamma'(2)=1-\geu$ gives
\begin{equation*}
 B_d=16\pi^2\int_{\Gamma\backslash\HH}F(z)
      \FP_{s=1}\Ec_d(z,s)\dd\mu(z)
      +R\big(\log(4\pi)-1+\geu\big).
\end{equation*}
Hence \eqref{eq:shift} takes the form
\begin{equation*}
 D_d=8\pi^2\int_{\Gamma\backslash\HH}F(z)
        \FP_{s=1}\big(\Ec_N(z,s)+\Ec_d(z,s)\big)\dd\mu(z)
       +R\left(\log 2-1+\frac12\log w_d\right).
\end{equation*}
For squarefree $N$ there is a single cusp of each type. Taking the
negative of this formula recovers \cite[(8.5)]{PR}, since the centred
square in that convention is the negative of the centred square of
$Y_c$.

\subsection{The symmetric square convention}
Following \cite[\S8.2.1]{PR}, set
\begin{equation*}
 \zeta^{(N)}(s)=\zeta(s)\prod_{p\mid N}(1-p^{-s}),\qquad
 L_*(s)=\zeta^{(N)}(2s)\sum_{n\ge1}\lambda_f(n^2)n^{-s},
\end{equation*}
so that the Euler factor of $L_*$ is $(1-p^{-s-1})^{-1}$ at
$p\parallel N$ and $1$ at $p^2\mid N$. Since
$\lambda_f(n)^2=\sum_{k\mid n,\ (k,N)=1}\lambda_f((n/k)^2)$, we have
\begin{equation*}
 \Ac_N(s)=\frac{\zeta^{(N)}(s)}{\zeta^{(N)}(2s)}L_*(s),
 \qquad R=\frac6{\pi^2}\prod_{p\mid N}(1+p^{-1})^{-1}L_*(1).
\end{equation*}
Expanding the first identity at $s=1$ and using \eqref{eq:exact} gives,
for every exact divisor $d\mid N$,
\begin{equation*}
 \frac{D_d}{R}=\frac{L_*'(1)}{L_*(1)}
     -2\frac{\zeta'(2)}{\zeta(2)}
     +\sum_{p\mid N}\frac{\log p}{p+1}
     +\frac12\log\frac Nd-\log(2\pi),
\end{equation*}
which in particular determines the reference shift $D_N$ at every level.

\subsection{Comparison with the Gaussian limit}
Kim and Lee \cite[Theorem~B]{KL} divide the sum and difference of the
two integrals of $f(z)\dd z$ from $a/c$ and $-a/c$ to $i\infty$ by
periods $\Omega_f^\pm$ chosen to make the symbols real. In the
convention of Corollary~\ref{cor:MR} their two symbols are
$-X_c/(\pi i\Omega_f^+)$ and $-Y_c/(\pi\Omega_f^-)$, respectively.
Dividing \eqref{eq:variance} by $\pi^2|\Omega_f^\pm|^2$ gives the
slope $R/(\pi^2|\Omega_f^\pm|^2)$ and the shift
$D_d/(\pi^2|\Omega_f^\pm|^2)$. The slope is the variance of the
limiting Gaussian. In particular, for $[a/c]_E/\sqrt{\log c}$ this
variance is $R/\Omega_E^2$, as in Corollary~\ref{cor:MR}. Thus the two
constants in \cite[p.~24]{MR} agree.

\section{Quadratic twists at the prime three}\label{sec:twist}

Cusps of the same width can have different variance shifts.
We exhibit the extra term for a family in which the exponent of $3$
in the level increases from one to two. Write $\chi$ for the
nontrivial character modulo $3$. In this section $\Ac_d(H;s)$,
$B_d(H)$, $D_d(H)$ and $R_H$ refer to the newform $H$ at its own
level.

\begin{theorem}\label{th:twist}
Let $3\nmid M$ and let $g$ be a normalised newform of weight two,
level $3M$ and trivial character. Then $f=g\otimes\chi$ is a
normalised newform of level $9M$ with trivial character. We have $R_f=8R_g/9$. For every
$e\mid M$ and $a\in\{0,1,2\}$,
\begin{equation}\label{eq:twist}
 \frac{D_{3^ae}(f)}{R_f}-\frac{D_{3e}(g)}{R_g}
 =\left(\frac18+\ind_{a=0}-\frac38\ind_{a=1}\right)\log 3 .
\end{equation}
In particular $D_{3e}(f)-D_{9e}(f)=-(3/8)R_f\log 3$.
\end{theorem}

\subsection{The level of the twist}
Since $a_f(n)=\chi(n)a_g(n)$ and $a_g(3n)=a_g(3)a_g(n)$, comparison
of coefficients gives
\begin{equation}\label{eq:translations}
 \begin{split}
 i\sqrt3\, f(z)&=g(z+1/3)-g(z-1/3),\\
 g(z)+g(z+1/3)+g(z-1/3)&=3a_g(3)g(3z).
 \end{split}
\end{equation}
Because $3\parallel 3M$, we have $a_g(3)=\pm1$ and the Atkin--Lehner
eigenvalue of $g$ at $3$ is $-a_g(3)$ \cite{AL}.

For $t=\pm1$ and $9\mid L$, the translation $T_{t/3}$ normalises $\Gamma_0(L)$.
Indeed a matrix in this group has diagonal entries congruent modulo
$3$ and lower left entry divisible by $9$, so conjugation by
$T_{t/3}$ preserves integrality and the lower left entry. Thus $f$
is cuspidal of level $9M$ and trivial character. The Hecke relations
at $p\nmid 9M$ show that $f$ is an eigenform there with eigenvalue
$\chi(p)a_g(p)$.

For $v=M$ or $2M$ we claim that
\begin{equation}\label{eq:neighbours}
 i\sqrt3\, (f|_2U_{3v})(z)
 =\chi(v)\big(3a_g(3)g(3z)+g(z-\chi(v)/3)\big).
\end{equation}
When $t=-\chi(v)$ we have
\begin{equation*}
 T_{t/3}U_{3v}=\frac13
 \begin{pmatrix}1+tv&t\\3v&3\end{pmatrix}\diag(3,1).
\end{equation*}
The middle factor is an Atkin--Lehner matrix of determinant $3$ at
level $3M$, since $3\mid1+tv$ and $M\mid v$. Hence
$(g|_2T_{t/3}U_{3v})(z)=-3a_g(3)g(3z)$. When $t=\chi(v)$, the upper
right entry of $T_{t/3}U_{3v}T_{t/3}$ is $t(2+tv)/3\in\Z$, so the
product lies in $\Gamma_0(3M)$ and $(g|_2T_{t/3}U_{3v})(z)=g(z-t/3)$.
The first identity in \eqref{eq:translations} now gives
\eqref{eq:neighbours}.

\newpage
\begin{lemma}\label{lem:new}
The form $f$ is new at level $9M$.
\end{lemma}

\begin{proof}
Since $\Gamma_0(9M)$ has index $3$ in $\Gamma_0(3M)$ and the three
matrices $U_{3Mj}$ ($0\le j\le2$) are pairwise inequivalent under left
multiplication by $\Gamma_0(9M)$, they represent
$\Gamma_0(9M)\backslash\Gamma_0(3M)$. Because $\chi(M)=-\chi(2M)$,
summing \eqref{eq:translations} and \eqref{eq:neighbours} gives the
trace identity $\sum_{j=0}^2 f|_2U_{3Mj}=0$, which implies
orthogonality to all forms of level $3M$.

Take $W_9=\left(\begin{smallmatrix}9a&b\\9Mc&9d\end{smallmatrix}\right)$
of determinant $9$. We have $bMc\equiv-1\pmod3$, so $b+Mc\equiv0\pmod3$.
Direct multiplication gives
\begin{equation*}
 \frac13 T_{t/3}W_9T_{t/3}
 =\begin{pmatrix}3a+tMc&t(a+d)+(b+Mc)/3\\
                  3Mc&3d+tMc\end{pmatrix}\in\Gamma_0(3M).
\end{equation*}
Thus $g|_2T_{t/3}W_9=g|_2T_{-t/3}$ and $f|_2W_9=-f$. Since
$W_9\diag(1/3,1)$ is an Atkin--Lehner matrix at level $3M$ of
determinant $3$, $W_9$ maps the space of forms $h(z)$ of level $3M$
onto the space of forms $h(3z)$. Unitarity proves orthogonality to
the second space as well.

Next fix a prime $p\mid M$. The subspace generated by $h(z)$ and
$h(pz)$ for $h$ of level $9M/p$ is preserved by $T_{\pm1/3}$, because
$9\mid9M/p$ and a translation by $t/3$ on $h(pz)$ induces one by
$pt/3$ on $h$. To check that $g$, viewed at level $9M$, is orthogonal
to this subspace, we trace $h(z)$ and $h(pz)$ down to level $3M$.
Because $p\ne3$, the matrices $U_{3Mj}$ ($0\le j\le2$) also represent
$\Gamma_0(9M/p)\backslash\Gamma_0(3M/p)$, so the first trace has level
$3M/p$. In the second trace, we move $\diag(p,1)$ past $U_{3Mj}$ via
\begin{equation*}
 \diag(p,1) U_{3Mj}=U_{3Mj/p}\diag(p,1).
\end{equation*}
The matrices $U_{3Mj/p}$ form another set of representatives for the
same quotient. The second trace is therefore the first trace evaluated
at $pz$. Both traces are old at level $3M$ and hence orthogonal to
$g$. Adjointness of trace and inclusion gives orthogonality at level
$9M$. Since the translations $T_{\pm1/3}$ are unitary, $f$ is
orthogonal to this subspace for each $p\mid M$.

Thus $f$ lies in the newspace. Since $a_f(1)=1$ and $f$ is a Hecke
eigenform away from $9M$, it is a normalised newform.
\end{proof}

\subsection{Averaging at the three denominator types}
Fix $e\mid M$. The width $w_{3e}=M/(M,e^2)$ is the same at levels
$3M$ and $9M$. It is also the width of type $9e$ at level $9M$.
As $u$ runs through positive representatives of $\U_{M/e}$, the
fractions $1/(9eu)$ and $1/(3eu)$
each sample the type $3e$ cusps at level $3M$ uniformly. Indeed, by
Lemma~\ref{lem:lift} their parameters are $3u$ and $u$ modulo
$(e,M/e)$. At level $9M$ the first fraction samples type $9e$
uniformly. The fractions $1/(9eu+3Mj)$ with $j=1,2$ together sample
type $3e$ uniformly. Their parameters $3u+(M/e)j$ reduce to $3u$
modulo $(e,M/e)$ and to the two units modulo $3$.

Since $w_{3e}^2\equiv1\pmod3$, we may translate $g$ by
$tw_{3e}^2/3$ in place of $t/3$ for $t=\pm1$. The commutator
$T_{tw_{3e}^2/3}U_{9eu}T_{-tw_{3e}^2/3}U_{9eu}^{-1}$ is integral
and its lower left entry is $27tw_{3e}^2e^2u^2$, divisible by $3M$
since $M\mid w_{3e}e^2$. Thus the commutator fixes $g$. Moving
the translation past $U_{9eu}$ and scaling to width one gives
\begin{equation}\label{eq:commute}
 \big(g|_2T_{t/3}U_{9eu}\diag(w_{3e},1)\big)(z)
 =g_{1/(9eu)}(z+tw_{3e}/3).
\end{equation}

Now apply $U_{9eu}\diag(w_{3e},1)$ to the second identity in
\eqref{eq:translations}. Using \eqref{eq:commute} on the left and
$\diag(3,1)U_{9eu}=U_{3eu}\diag(3,1)$ on the right gives
\begin{equation*}
 \sum_{t=-1}^1 g_{1/(9eu)}(z+tw_{3e}/3)
   =3a_g(3)g_{1/(3eu)}(3z).
\end{equation*}
The sum on the left selects exactly the multiples of $3$, with a
factor of three. Comparing coefficients and using $|a_g(3)|=1$ gives
\begin{equation*}
 |\lambda_{g_{1/(9eu)}}(3n)|^2
   =\frac13|\lambda_{g_{1/(3eu)}}(n)|^2 .
\end{equation*}
Since the two fractions sample the same cusps with the same
multiplicities, the multiples of $3$ contribute
$3^{-s-1}\Ac_{3e}(g;s)$ to the average in \eqref{eq:cusprs}.

\begin{proof}[Proof of Theorem~\ref{th:twist}]
Newness follows from Lemma~\ref{lem:new}. For type $9e$, the first
identity in \eqref{eq:translations} and \eqref{eq:commute} remove
the coefficients at multiples of $3$ and preserve the absolute values
of the others. For type $3e$, write $U_{9eu+3Mj}=U_{3Mj}U_{9eu}$.
By \eqref{eq:neighbours}, the second identity of \eqref{eq:translations}
and \eqref{eq:commute}, the $n$th coefficient of $g_{1/(9eu)}$ is
multiplied, up to sign, by
\begin{equation*}
 \frac{3\ind_{3\mid n}+\e(-\chi(Mj)nw_{3e}/3)}{i\sqrt3}.
\end{equation*}
The squared modulus is $1/3$ if $3\nmid n$ and $16/3$ if $3\mid n$.
For type $e$, apply \eqref{eq:AL} with exact divisor $9$. We obtain
\begin{equation}\label{eq:local}
 \begin{split}
 \Ac_e(f;s)=\Ac_{9e}(f;s)&=(1-3^{-s-1})\Ac_{3e}(g;s),\\
 \Ac_{3e}(f;s)&=\frac{1+15\cdot 3^{-s-1}}{3}\Ac_{3e}(g;s).
 \end{split}
\end{equation}
Both factors equal $8/9$ at $s=1$, so $R_f=8R_g/9$. Their logarithmic
derivatives at $s=1$ are $(\log 3)/8$ and $-5(\log 3)/8$, respectively,
and \eqref{eq:local} gives
\begin{equation*}
 \frac{B_{3^ae}(f)}{R_f}-\frac{B_{3e}(g)}{R_g}
 =\left(\frac18-\frac34\ind_{a=1}\right)\log 3.
\end{equation*}
Taking $a=2$ and $e=M$ gives the term at $\infty$. At level $9M$, type
$e$ has width $9w_{3e}$ whereas types $3e$ and $9e$ have width $w_{3e}$, and
substituting into \eqref{eq:shift} proves \eqref{eq:twist}.
\end{proof}

\subsection{The six shifts at level 45}
Take $M=5$. In terms of Dedekind's eta function, the product
\begin{equation*}
 g(z)=\eta(z)\eta(3z)\eta(5z)\eta(15z)
\end{equation*}
is the normalised newform of level $15$. Indeed both sums in the
eta quotient criterion are $24$, the product $1\cdot3\cdot5\cdot15$
is a square and all cusp orders are positive
\cite[Theorems~1.2 and~1.4]{AA}. The genus formula gives dimensions
one and three at levels $15$ and $45$ and zero at levels $1,3,5,9$.
Thus $g$ spans $S_2(\Gamma_0(15))$, and the two oldforms $g(z)$
and $g(3z)$ leave a one-dimensional newspace at level $45$.
By Theorem~\ref{th:twist} it is spanned by $f=g\otimes\chi$.

The product gives $a_g(3)=-1$. At the two cusps of type $15$,
\eqref{eq:neighbours} therefore gives
\begin{align*}
 i\sqrt3\,(f|_2U_{15})(z)&=3g(3z)-g(z+1/3),\\
 i\sqrt3\,(f|_2U_{30})(z)&=g(z-1/3)-3g(3z).
\end{align*}
Since $15$ is squarefree, \eqref{eq:exact} applies to $g$ at every
cusp. Subtracting the case $d=45$ from \eqref{eq:twist} yields the
corrections to the width term for $f$ shown below.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
$d$ & $1$ & $3$ & $5$ & $9$ & $15$ & $45$ \\
\midrule
$w_d$ & $45$ & $5$ & $9$ & $5$ & $1$ & $1$ \\
$(D_d-D_{45})/R-\half\log w_d$
 & $0$ & $-\frac38\log 3$ & $0$ & $0$ & $-\frac38\log 3$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
In particular, $D_3-D_9=D_{15}-D_{45}=-(3/8)R\log 3$.

\subsection*{AI disclosure}
LLMs were used to search the literature, develop the proofs, draft and
revise the manuscript, and conduct the numerical experiments.
The author has checked the overall proof strategy.

\clearpage
\appendix
\section{An alternative bilinear estimate}\label{app:alternative}

Replacing \eqref{eq:bp} by \cite[Theorem~1.1]{MQW} while retaining
Lemma~\ref{lem:shifted} of Section~\ref{sec:shifts} gives
\eqref{eq:variance} with $1/400$ in place of $1/72$.

Take $\delta=1/400$ in \eqref{eq:lengths}, so
$H\ll_N q^{51/100+\eta}$ by \eqref{eq:dual-length}.
For equal intervals and $a\in\U_q$, restoring the factor $\sqrt q$
in the normalised Kloosterman sums of Mili\'cevi\'c, Qin and Wu
gives
\begin{equation}\label{eq:mqw}
 \left\|\big(S(ajm,1;q)\big)_{1\le j,m\le H}\right\|_{2\to2}
 \ll_\eta q^\eta
 \left(q^{2/3}H^{1/2}+q^{7/10}H^{29/50}+q^{43/64}H^{5/8}\right).
\end{equation}
The length conditions are $H^{12/5}<q^{3/2}$ and $H^2\le q^{5/4}$.
Equal intervals satisfy the ratio condition.

To use \eqref{eq:mqw} for the matrix in \eqref{eq:bp}, first suppose
$(j,m,q)=1$. Then $S(aj,m;q)=S(ajm,1;q)$. Indeed, at each
$p^k\Vert q$, substitute $mv$ for the summation variable if $p\nmid m$,
and $(ajv)^{-1}$ otherwise. In the latter case $p\nmid aj$.
Together these substitutions give a bijection of $\U_q$ and reduce
the phase to $ajmv+\bar v$.

In general, group the entries by $g=(j,m,q)$. Reduction of units
modulo $q/g$ has equal fibres, so the preceding identity gives
\begin{equation*}
 S(aj,m;q)=\frac{\ph(q)}{\ph(q/g)}
             S\big(a(j/g)(m/g),1;q/g\big).
\end{equation*}
Keep the rows and columns divisible by $g$ and insert the factor
$\sum_{r\mid(j/g,m/g,q/g)}\mu(r)$ to impose coprimality. For each
$r\mid q/g$ the restriction to multiples of $r$ in the reduced
indices only sets rows and columns to zero. This cannot increase
the operator norm. After reindexing, apply \eqref{eq:mqw} at modulus
$q/g$ with length $\lfloor H/g\rfloor$. The length conditions hold
uniformly for small $\eta$ and large $q$, since $g\le H$,
$q/g\to\infty$ and $H/g\ll_N(q/g)^{51/100+\eta}$.

The factor $\ph(q)/\ph(q/g)$ is at most $g$. Each term on the right
of \eqref{eq:mqw} has total degree greater than one in $q,H$.
Thus replacing them by $q/g,H/g$ absorbs this factor in all three
terms. Summing over $g$ and $r$ costs $q^{O(\eta)}$, so the same
bound applies to the matrix in \eqref{eq:bp} up to this loss.
The three savings in the exponent of $q$ are
\begin{equation*}
 \frac13-\frac{51}{200}=\frac{47}{600},\qquad
 \frac3{10}-\frac{29}{50}\frac{51}{100}=\frac{21}{5000},\qquad
 \frac{21}{64}-\frac58\frac{51}{100}=\frac3{320}.
\end{equation*}
Each exceeds $1/400$. Applying \eqref{eq:norm} and restoring the
factors as in \eqref{eq:restore} proves the claim, since the preceding
estimates in Sections~\ref{sec:shifts} and~\ref{sec:long} hold for this
choice of $\delta$.

\end{document}